\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={Eigenvalues of shifted Hankel matrices and radii of meromorphy},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{Eigenvalues of shifted Hankel matrices and radii of meromorphy}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each fixed matrix size we characterize when the ordinary eigenvalues of successive Hankel blocks of a Taylor series recover all the corresponding radii of meromorphy. The test involves a bilinear Gram determinant at each strict change of radius. It holds for real coefficients and, for complex coefficients, after all but finitely many positive dilations. We quantify the loss at the first failed test. A single simple pole can already produce nilpotent blocks.
\end{abstract}

\section{The question}
Bouteiller's Problem 7.38 in Hayman and Lingham \cite{HL} asks how far a pole formula for positive Hankel matrices extends. We use the usual Hankel indexing and include every eigenvalue. For an analytic germ $f(z)=\sum_{j\ge0}a_jz^j$ at zero and a fixed $d\ge1$, put
\[
 H_n=(a_{n+i+j})_{0\le i,j<d},\qquad
 |\lambda_1(n)|\ge\cdots\ge|\lambda_d(n)|,
\]
where eigenvalues have algebraic multiplicity. Write $R_m$ for the supremum of radii of centered disks to which the germ continues meromorphically with at most $m$ poles, counted with multiplicity. Put $r_j=1/R_{j-1}$, with $1/\infty=0$. This formulation also handles singularities other than poles.

For singular values $s_1\ge\cdots\ge s_d$, the relation
$\limsup_n s_j(H_n)^{1/n}=r_j$ is due to Prokhorov \cite[Theorem 4.1]{P}. Indeed, his bilinear form in Section 2.2 has matrix $(a_{N+m+1-i-j})_{0\le i,j\le m}$. Reversing both indices gives our block with $d=m+1$, $n=N+1-m$. A preliminary dilation to ensure analyticity on the closed unit disk only multiplies the block by a scalar exponential and fixed invertible diagonal factors on either side, so singular-value rates scale accordingly. This already covers real symmetric matrices in absolute value. See also Beauduin \cite[Section 3]{B} on least singular values.

For complex coefficients the distinction matters. With $d=2$ and $f(z)=1/(1-\mathrm{i}z)$ we have $H_n=\mathrm{i}^n vv^T$ with $v=(1,\mathrm{i})^T$. Since $v^Tv=0$, both eigenvalues vanish for every $n$, although $r_1=1$. We give an exact test for the ordinary eigenvalue formula. We make no claim of priority for the singular-value or real case.

\section{A test at the changes of radius}
Call $k<d$ a break if $r_k>r_{k+1}$. Choose $R_{k-1}<R<R_k$. The open disk of radius $R$ contains exactly $k$ poles with multiplicity, since fewer would contradict the definition of $R_{k-1}$. These poles are independent of the choice of $R$. For a pole $1/\alpha$ of multiplicity $h$ include in $V_k$ the $h$ columns
\[
 (i^u\alpha^i)_{0\le i<d},\qquad 0\le u<h,\qquad 0^0=1.
\]
The first $k$ rows form an invertible matrix. Indeed, a left null vector of this square block defines a polynomial $p$ of degree $<k$ with $(z\,d/dz)^u p(\alpha)=0$ for all the displayed pairs. Since $\alpha\ne0$, these conditions give $k$ zeros with multiplicity.

\begin{theorem}\label{test}
The equalities
\begin{equation}\label{goal}
 \limsup_{n\to\infty}|\lambda_j(n)|^{1/n}=r_j\qquad(1\le j\le d)
\end{equation}
hold simultaneously if and only if $\det(V_k^T V_k)\ne0$ at every break, with ordinary transpose. When the test holds, a single subsequence realizes all the rates, and the limsups through the last break are limits. If $k$ is the first failed test and $\ell$ is the preceding break (zero if absent), then
\[
 \limsup_n |\lambda_k(n)|^{1/n}\le r_k
 (r_{k+1}/r_k)^{1/(2(k-\ell))}<r_k.
\]
\end{theorem}

\begin{proof}
Write $P_j(n)=\prod_{i=1}^j|\lambda_i(n)|$ and $U_j=\prod_{i=1}^jr_i$, with empty products one. Subtracting principal parts on a disk of radius $\rho<R_{j-1}$ with no pole on the boundary leaves coefficients $O(\rho^{-n})$ by Cauchy's estimate. Each pole $1/\alpha$ of multiplicity $h$ contributes coefficients $\alpha^n Q(n)$ for a polynomial $Q$ of degree $h-1$, hence a block of rank at most $h$ by binomial expansion. The total rank removed is at most $j-1$. The singular-value minimax principle and then $\rho\uparrow R_{j-1}$ give $\limsup s_j(H_n)^{1/n}\le r_j$. The spectral radius of the $j$th exterior power is bounded by its operator norm, so
\begin{equation}\label{upper}
 P_j(n)\le\prod_{i=1}^j s_i(H_n),\qquad
 \limsup_n P_j(n)^{1/n}\le U_j.
\end{equation}

Fix a break $k$ and use the disk of radius $R$ above. With $\tau=1/R<r_k$ write
\[
 H_n=L_n+E_n,\qquad L_n=V_k B_n V_k^T,\qquad \|E_n\|=O(\tau^n).
\]
Here $L_n$ collects the principal parts. For each pole the corresponding block of the block diagonal $B_n$ has entries $\alpha^n[x^u y^v]Q(n+x+y)$ for $0\le u,v<h$, where brackets extract coefficients. After removal of $\alpha^n$ the entries vanish for $u+v\ge h$, and those on $u+v=h-1$ are nonzero constants. Thus $|\det B_n|=cU_k^n$ with $c>0$, since the first $k$ radii are precisely the moduli of these poles repeated according to multiplicity.

Let $e_k(A)$ be the sum of principal minors of size $k$, equivalently the elementary symmetric function of the eigenvalues. Cauchy--Binet gives
\[
 e_k(L_n)=\det B_n\,\det(V_k^T V_k).
\]
In each principal minor expand by columns, then by the rows paired with the $b$ columns from $E_n$. Each term for $1\le b\le k$ is bounded by
$\|E_n\|^b\prod_{i=1}^{k-b}s_i(L_n)$ by the exterior-power norm bound for minors. Since $s_i(L_n)\le s_i(H_n)+\|E_n\|$, its upper exponential rate is at most $\tau^b U_{k-b}\le\tau U_{k-1}$. There are boundedly many terms. Consequently
\[
 \limsup_n |e_k(H_n)-e_k(L_n)|^{1/n}\le\tau U_{k-1}<U_k.
\]
At a passing break, $|e_k(H_n)|^{1/n}\to U_k$. Since $|e_k(H_n)|\le \binom{d}{k}P_k(n)$, \eqref{upper} gives $P_k(n)^{1/n}\to U_k$. At a failed break the upper rate of $|e_k(H_n)|$ is strictly below $U_k$.

If $\ell$ is zero or a passing break and there is no intervening break before $j>\ell$, ordering gives, for large $n$,
\[
 |\lambda_j(n)|^{j-\ell}\le P_j(n)/P_\ell(n).
\]
Since $U_\ell>0$ and $r_{\ell+1}=\cdots=r_j$, the upper rate of $|\lambda_j|$ is at most $r_j$. This also applies when $r_j=0$.

Suppose $k$ is the first failed break. Let $R\uparrow R_k$ in the error estimate, giving upper rate $U_{k-1}r_{k+1}$ for $|e_k(H_n)|$. Every term in $e_k$ except the first product has modulus at most $P_{k-1}|\lambda_{k+1}|$. Multiplying by $P_k$ avoids division at singular matrices and gives
\[
 P_k^2\le |e_k(H_n)|P_k+\left(\binom dk-1\right)P_{k-1}P_{k+1}.
\]
By \eqref{upper} the right side has upper rate at most $U_k^2r_{k+1}/r_k$. Taking square roots, dividing by $P_\ell$ and using the preceding ordering inequality proves the claimed loss, including $r_{k+1}=0$.

Finally suppose all tests pass. All individual upper bounds now hold. At any break the product attains its positive rate in the limit, so each of its factors attains its own rate in the limit as well. If $r_d=0$, the positive rates either end at a break or are absent, and the zero rates are automatic. If $r_d>0$, Hadamard's determinant formula \cite{H,P,P2} gives
\[
 \limsup_n|\det H_n|^{1/n}=U_d.
\]
Along a subsequence attaining this positive rate, the individual upper bounds force equality for every factor.
\end{proof}

\section{Dilations}
For real coefficients the column space of each $V_k$ is stable under conjugation and has a real basis. In this basis its bilinear Gram matrix is positive definite. For any complex germ the test holds for $f(tz)$ for all but finitely many $t>0$ at fixed $d$. Indeed the breaks are unchanged and $V_k$ becomes $\operatorname{diag}(1,t,\ldots,t^{d-1})V_k$. By Cauchy--Binet the resulting determinant is
\[
 \sum_{|I|=k} t^{2\sum_{i\in I}i}\det(V_k[I,:])^2,
 \qquad I\subset\{0,\dots,d-1\}.
\]
Its lowest power occurs only for the first $k$ rows, whose determinant is nonzero. Taking the union over breaks gives at most $\sum_k k(d-k)$ exceptional positive dilations, by counting roots in $t^2$ after factoring out the lowest power. A countable exceptional set suffices for all sizes at once.

\section{A sharp two-pole example}
Let $d=2$ and $f(z)=(1-\mathrm{i}z)^{-1}+(1-az)^{-1}$ for $0<a<1$.
The first column vector $(1,\mathrm{i})^T$ is isotropic, so the first test fails.
The trace is $(1+a^2)a^n$ and the determinant is $(a-\mathrm{i})^2(\mathrm{i}a)^n$.
The trace is negligible compared with the square root of the absolute determinant. The quadratic formula therefore gives both rates equal to $\sqrt a$, attaining the estimate at $k=1$.

\section*{Acknowledgment of AI assistance}
OpenAI ChatGPT was used to develop the argument, draft and revise the text, check the proof and search the literature.

\end{document}